\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=25mm,top=25mm,bottom=24mm,headheight=15pt,headsep=7mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{163C51}
\definecolor{teal}{HTML}{006C6A}
\definecolor{mute}{HTML}{45616C}
\usepackage[unicode,colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,bookmarksnumbered=true,pdfdisplaydoctitle=true]{hyperref}
\hypersetup{pdftitle={Strong Hall bounds on thin sets in the line and the plane},pdfauthor={},pdfkeywords={Hall's conjecture, squares and cubes, thin sets, Hilbert irreducibility, radicals, Diophantine approximation, Vojta inequality}}
\makeatletter
\def\ps@hall{%
 \def\@oddhead{\vbox{\color{ink}\small\hbox to\textwidth{\textsc{Squares and cubes}\hfil Strong Hall bounds on thin sets}\vskip 4pt\hrule height .25pt}}%
 \let\@evenhead\@oddhead
 \def\@oddfoot{\hfil\thepage\hfil}\let\@evenfoot\@oddfoot
 \def\sectionmark##1{}\def\subsectionmark##1{}}
\makeatother
\newtheorem{thm}{Theorem}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newcommand{\Q}{\mathbb Q}

\newcommand{\Z}{\mathbb Z}
\newcommand{\CC}{\mathbb C}
\newcommand{\PP}{\mathbb P}
\newcommand{\eps}{\varepsilon}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\ov}{\overline}

\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\disc}{Disc}

\DeclareMathOperator{\Gal}{Gal}
\newcommand{\A}{\mathbb A}
\newcommand{\divi}{\operatorname{div}}
\newcommand{\cO}{\mathcal O}

\newcommand{\rs}{\mathrm{red}}
\newcommand{\height}{h}

\newcommand{\Th}{\mathcal T}
\newcommand{\calN}{\mathcal N}
\newcommand{\hypA}{\textup{(A)}}
\newcommand{\hypV}{\textup{(V)}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}Strong Hall bounds on thin sets\\[3pt]in the line and the plane\par}
\vspace{7pt}
{\small\color{mute}18 December 2026}
\end{center}
\begin{abstract}
Let $x,y$ be positive integers, $k=x^3-y^2\ne0$ and $R=|k|/\sqrt{x}$. Assuming the rational $abc$ inequality, we prove that $R$ is bounded away from zero when $x^3/k$ belongs to a fixed thin subset of $\mathbb P^1(\mathbb Q)$. We determine two necessary ramification profiles for covers contributing infinitely often. Assuming the truncated Vojta inequality for rational points on curves and surfaces, we obtain the same lower bound when $(x,y)$ belongs to any fixed thin subset of $\mathbb A^2(\mathbb Q)$. In both cases the bound depends on the set. For fixed $B>0$, all pairs with $R\le B$ in the indicated set lie on finitely many plane curves. There are $O(\log T)$ such pairs with $x\le T$, and their ratios have only finitely many limit points, all positive quadratic irrationals. We also treat rational functions of bounded degree with varying coefficients under a moving binary forms inequality. Along a hypothetical sequence with $R\to0$, we prove eventual full Galois specialization and give a formula for the growth of field discriminants.
\end{abstract}
\noindent{\small\textit{2020 Mathematics Subject Classification.} Primary 11D25, 11J97. Secondary 11G50, 12E25, 14G05.}

\section{Two thin-set theorems}
For positive integers $x,y$ write
\[
  k=x^3-y^2\ne0,\qquad K=|k|,\qquad R=K/\sqrt{x},\qquad z=x^3/k .
\]
The strong form of Hall's conjecture asks for a positive absolute lower bound for $R$ \cite{hall,elkies}. A lower bound $K\gg_\eps x^{1/2-\eps}$ for each $\eps>0$ permits $R$ to tend to zero. We study which algebraic restrictions on the pairs prevent this.

For $V=\PP^1$ or $\A^2$ over $\Q$, a \emph{thin set} in $V(\Q)$ is a subset of a finite union of proper closed subsets and images of rational points under dominant generically finite maps $W\to V$ of degree at least two with $W$ integral \cite[Chapter~3]{serre}. One may shrink to a dense open, adding a proper closed subset to the exceptions. On the line we may thus use smooth projective geometrically integral source curves and a finite exceptional set. Indeed rational points on a non-geometrically-integral source lie in a proper closed subset in characteristic zero.

\begin{thm}[The line]\label{th:thin}
Assume the rational $abc$ inequality \hypA. For each fixed thin set $\Th\subset\PP^1(\Q)$ there exists $c_\Th>0$ such that
\[
                       z\in\Th\quad\Longrightarrow\quad K\ge c_\Th\sqrt x.
\]
For each $B>0$ all such pairs with $R\le B$ lie in a proper closed subset of the $(x,y)$-plane depending only on $\Th,B$.
\end{thm}

\begin{thm}[The plane]\label{th:main}
Assume the truncated Vojta inequality \hypV\ for rational points on curves and surfaces. For each fixed thin set $\Xi\subset\A^2(\Q)$ there exists $c_\Xi>0$ such that
\[
                    (x,y)\in\Xi\quad\Longrightarrow\quad K\ge c_\Xi\sqrt x.
\]
For each $B>0$ all such pairs with $R\le B$ lie in a proper closed subset of the plane depending only on $\Xi,B$.
\end{thm}

\begin{cor}\label{co:count}
In either theorem the number of indicated pairs with $R\le B$ and $x\le T$ is $O(\log(2T))$ for $T\ge1$, with the set and $B$ fixed. The limits of $R$ along sequences of these pairs with $x\to\infty$ form a finite set. Every limit belongs to $\Q_{>0}\sqrt D$ for some squarefree integer $D>1$.
\end{cor}

This corollary follows from the fixed-curve argument in Proposition~\ref{pr:fixed}. The order of growth is attained by a Pell family. No constant uniform over all thin sets is asserted. For example, each individual pair lies in a thin set consisting of one point.

\paragraph{How the two statements fit together.}
Write $a=y/x$. Since $x=a^2z/(z-1)$ and $y=a^3z/(z-1)$, the function field of the plane is $\Q(z,a)$. Every integral cover of the $z$-line remains integral of unchanged degree after adjoining the independent variable $a$. Thus the plane theorem includes the line conclusion under its stronger hypothesis. The line proof uses only \hypA\ and determines the two possible ramification profiles in Proposition~\ref{pr:profile}. In the proof on the plane it disposes of every cover that induces a nontrivial extension of the $z$-line.

For the remaining covers, a logarithmic differential on a smooth surface gives a divisor $E$ of small height along a putative Zariski generic sequence. The key arithmetic step is to exclude every nonconstant function of small height on this surface. It follows that each linear system $|mE|$ consists of just one divisor. We prove that the geometric generic fibre over $z$ must then be rational with just two marks. Local orders at the primes of $x,y,k$ rule out the resulting power map.

\paragraph{An application to single coordinates.}
Under \hypV, Theorem~\ref{th:main} and Corollary~\ref{co:count} apply if any one of $x,y,k$ or $K$ belongs to a fixed thin subset of the rational line. Indeed, the generic fibres of $x$ and $y$ are lines, and that of $k$ is the geometrically integral curve $Y^2=X^3-k$ over $\Q(k)$. Hence each pullback of a line cover stays integral of the same degree. For $K$ take the union for the two signs. In particular none of these quantities can belong infinitely often to the image of a fixed rational function of degree at least two along a sequence with $R\to0$.

\paragraph{Earlier work and inputs.}
The distinction between polynomial and Fermat--Pell constructions, their degree restrictions and the appearance of three-point covers in extremal families are discussed by Elkies \cite[\S4.1]{elkies}. That discussion includes the modular interpretation of Danilov's family \cite{dan}. Dujella \cite{duj} constructs polynomial examples close to the degree bound. Laniewski and M\"uller \cite{lm} study the weak inequality via approximation gains. Our question starts with an arbitrary finite cover. Even if its rational image is Zariski dense, we seek a proper closed set containing all bounded-ratio pairs in that image.

We use the inequalities stated in the preprints \cite{abc,voi} of OpenAI as explicit hypotheses. The fixed-curve argument uses neither. The additional moving binary forms inequality is confined to Section~\ref{sec:moving}. None of our results establishes a lower bound for $R$ on the whole plane.

\section{A restriction on algebraic families}\label{sec:families}
We first give an unconditional obstruction to a parametric disproof. It is a version of the polynomial and Fermat--Pell distinction discussed by Elkies \cite[Section 4.1]{elkies}. The argument also identifies the field of the limiting constant.

\begin{prop}\label{pr:fixed}
On any fixed algebraic curve in the $(x,y)$-plane over $\Q$, the positive integer pairs with $k\ne0$ satisfy $R\gg1$, with the constant depending on the curve. For fixed $B>0$ the number with $R\le B$ and $x\le T$ is $O(\log(2T))$. Each irreducible component contributing infinitely many such pairs has a single limit of $R$ as $x\to\infty$ through them. This limit is a positive rational multiple of $\sqrt D$ for a squarefree integer $D>1$.
\end{prop}
\begin{proof}
Pass to a component containing infinitely many such pairs. It is geometrically integral, since distinct conjugate components would intersect in only finitely many points. Remove singular points and take the smooth projective normalization. The points at infinity are exactly the poles of $x$ or $y$. By Siegel's theorem on integral points \cite[Part D]{hs} the genus is zero and there are at most two such points. The normalization has a rational point, so it is $\PP^1$. Here Siegel applies also after normalization. Any regular function on the normalized affine curve is integral over the original coordinate ring. Clearing the fixed denominators of a monic relation shows that its values at the integral pairs have bounded denominators over a fixed field of definition.

There is a real branch on which $x\to+\infty$, $y\sim x^{3/2}$ and $k=O(\sqrt x)$. If there is just one point at infinity, take it as infinity in a rational coordinate $t$. Then $x,y,k$ are polynomials with degrees $2m,3m,\le m$ for $m>0$. For any derivation $\partial$,
\begin{equation}\label{eq:wr}
          W=3y\partial x-2x\partial y
            =\frac{x\partial k-3k\partial x}{y}.
\end{equation}
With $\partial=d/dt$ this is a polynomial vanishing at infinity, hence zero. Then $x^3/y^2$ is constant, impossible since it tends to one and $k$ is nonzero.

If both points at infinity are rational, choose a parameter with these points at zero and infinity. Both $t$ and $1/t$ take rational values with bounded denominators. This gives only finitely many values. A nonreal pair is impossible since a subsequence tends to a real point at infinity. The remaining case is a real quadratic pair of points over $L=\Q(\sqrt D)$. Choose a coordinate $t$ over $L$ taking these points to zero and infinity. The nontrivial automorphism $\tau$ has $\tau(t)=a/t$ with $a\in\Q^*$, since $\tau^2(t)=t$. The functions $x,y,k$ are Laurent polynomials. Along a subsequence with $|t|\to\infty$, their top exponents are $2m,3m,h\le m$, respectively, and their bottom exponents are the negatives by conjugation.

Take $\partial=t\,d/dt$ in \eqref{eq:wr}. The Laurent polynomial $W$ is bounded at infinity. Since $\tau(W)=-W$ it is also bounded at zero. Thus $W$ is a nonzero constant in $\sqrt D\,\Q$ (meaning a rational multiple of $\sqrt D$), forcing $h=m$. More explicitly, if $x\sim A t^{2m}$, $y\sim B_1t^{3m}$ and $k\sim C t^m$, then $B_1^2=A^3$ and $W=-5mAC/B_1$. Thus
\[
                        \lim R=\frac{|W|}{5m}.
\]
The other end gives the same absolute value by conjugation. Finally $t$ has fixed norm $a$ at rational points and bounded denominators. After fixed scaling it is an algebraic integer of fixed nonzero norm. There are finitely many possible principal ideals. Their generators differ by units, forming geometric progressions in absolute value. The pole orders bound $|t|$ and $|1/t|$ polynomially in $T$ for $x\le T$. This gives the stated logarithmic count. Applying the argument with $B=1$ also proves the positive lower bound.

In fact the count on each irreducible component with infinitely many such pairs is $b\log T+O(1)$ with $b>0$. To see this, let $\epsilon>1$ generate the infinite part of the norm-one units of $L$. Taking all parameters with the fixed norm and allowed denominators gives a finite disjoint union of orbits $t=t_0\epsilon^j$, $j\in\Z$. Indeed after fixed scaling these elements generate integral ideals of fixed norm, and signs may be separated. The norm condition is exactly the rationality condition $\tau(t)=a/t$ on the parameter. Clearing a fixed denominator in the Laurent expressions for $x,y$ makes their integrality periodic in $j$, by reduction of $\epsilon$ in a finite unit group. Positivity and the inequalities $0<k^2\le B^2x$ are eventually constant in truth value on each end of an orbit, by the leading terms of real Laurent polynomials. On each contributing end $\log x=2m|j|\log\epsilon+O(1)$. Counting residue classes proves the claim, since only finitely many singular points can create duplications.
\end{proof}

\paragraph{Sharpness of the logarithmic count.}
In the family of Danilov and Elkies \cite{dan,elkies}, take integers $u,v$ with $u^2-5v^2=-1$, $v>0$ and $a=2u-11\equiv0\bmod 125$. Put
\[
 x=(a^2+10a+5)/20,\qquad y=|a^2+4a-1|v/20 .
\]
Indeed $(a+11)^2+4=20v^2$, so $5\mid v$ and both expressions are integral since $a$ is odd and $5\mid a$. The identity
\[
 (a^2+10a+5)^3-(a^2+22a+125)(a^2+4a-1)^2=1728a
\]
gives $k=27a/125$ and $z=(a^2+10a+5)^3/(1728a)$. Start at $(u,v)=(-682,305)$ and multiply $u+v\sqrt5$ repeatedly by a fixed positive power of $9+4\sqrt5$ congruent to $1$ modulo $125$ in $\Z[\sqrt5]$. Such a power exists by finiteness of the unit group modulo $125$. Eventually $u,v$ are positive and grow geometrically, and $R\to54/5^{5/2}<1$. This gives $\gg\log T$ distinct pairs up to $x\le T$ both on a fixed plane curve and over the image of a degree-six map.

\section{Primes of contact}\label{sec:prime}
By \hypA\ we mean the rational $abc$ inequality \cite[Theorem~A]{abc}. For each $\eta>0$ and coprime positive integers $a+b=c$ it gives
\[
                c^{1-\eta}\ll_\eta\rad(abc),
                \qquad\rad(n)=\prod_{p\mid n}p\quad(n\ne0).
\]
Call a prime \emph{exclusive} for one of $x,y,K$ if it divides that integer exactly once and divides neither of the others. We will also use the range $K\le x^{1/2+o(1)}$, which includes every sequence of bounded ratio with $x\to\infty$.
Put
\[
 X=\max(x^3,y^2),\qquad g=\gcd(x^3,y^2),\qquad
 A=x^3/g,\quad B_0=y^2/g,\quad C_0=k/g,\quad M=X/g .
\]
Then $A-B_0=C_0$ is primitive and $M$ is the largest of $A,B_0,|C_0|$. Write $P(n)=\prod_{p\parallel n}p$ for $n\ne0$. All constants with an $\eps$ subscript are valid for each fixed $\eps>0$.

\begin{lem}\label{le:once}
Under \hypA\ we have
\begin{equation}\label{eq:both}
 K\gg_\eps X^{1/6-\eps}g^{1/2+\eps},\qquad
 K P(K)\gg_\eps x^{1-\eps}.
\end{equation}
Along any sequence with $x\to\infty$ and $K\le x^{1/2+o(1)}$, we have
\begin{equation}\label{eq:sat}
 K=x^{1/2+o(1)},\quad g=x^{o(1)},\quad
 \frac{xyK}{\rad(xyK)}=x^{o(1)},\quad \log M\sim3\log x .
\end{equation}
For $n=x,y,K$, the product of those primes occurring once in $n$ and absent from the other two equals $n\,x^{o(1)}$.
\end{lem}
\begin{proof}
With $u=v_p(x),v=v_p(y)$ and $e=\min(3u,2v)>0$, we have $u+v-1\ge v\ge e/2$. Thus $\rad(xy)\le xy/\sqrt g$ and
\[
 M^{1-\eps}\ll_\eps\rad(AB_0C_0)
       \le\rad(xy)|C_0|\le X^{5/6} K/g^{3/2}.
\]
This proves the first inequality. Since $\rad(K)\le\sqrt{KP(K)}$, one may also use
\[
                 \rad(AB_0C_0)\le xy\sqrt{KP(K)}/g.
\]
Indeed at $p\mid g$ the exponent on the right is at least $u+v-e/2\ge1$, and at other primes this is immediate. Squaring the resulting estimate and decreasing the error parameter gives the second inequality.

For the sequence in the lemma the first bound gives the assertions on $K,g,M$, since $X\sim x^3$. Now $\rad(xyK)\ge\rad(AB_0C_0)\ge X^{1-o(1)}$ and $xyK=X^{1+o(1)}$. The contribution to $xyK$ of all primes of total exponent at least two, with their full powers, is at most $(xyK/\rad(xyK))^2$. This proves the last assertion.
\end{proof}

\paragraph{Marked curves.}
For a fixed smooth projective geometrically integral curve $C/\Q$, write $h_1$ for a height of degree one, obtained by dividing an ample logarithmic height by its degree. For a finite Galois-stable set $D$ of geometric points write $\calN_D(P)$ for the sum of $\log p$ over primes where $P$ reduces to a point of $D$, counted once. Choices of good models change the value by $O(1)$. We use the fixed-curve consequence of \hypA
\begin{equation}\label{eq:curve}
 (2g_C-2+\#D)h_1(P)\le\calN_D(P)+o(h_1(P))
\end{equation}
as $h_1(P)\to\infty$, for $P\in C(\Q)\setminus D$, where $g_C$ is the genus.

We recall the argument of Elkies \cite{abcM}. Choose a Belyi map $\psi$ over $\Q$ of degree $n$ taking $D$ into $S=\{0,1,\infty\}$, using the marked version of Belyi's theorem \cite[Theorem~6.1]{vf}. By Riemann--Hurwitz the reduced inverse image of $S$ has $n+2-2g_C$ points. Discard the finitely many points above $S$. Applying \hypA\ to $\psi(P)$ gives $n h_1(P)\le\calN_{\psi^{-1}(S)}(P)+o(h_1(P))$. The contact with each extra orbit of points is bounded above by the height of its reduced divisor plus $O(1)$. A divisor of degree $r$ has height $r h_1+o(h_1)$, by height comparison on a fixed curve \cite[Part B]{hs}. Subtracting the contribution of the extra points proves \eqref{eq:curve}. Here and below an inequality for every fixed positive error coefficient yields the indicated asymptotic statement.

\begin{lem}\label{le:basic}
Assume \hypA. Let $P_0$ be a fixed closed point of $\PP^1$ outside $S$, of degree $d$. Along a sequence as in \eqref{eq:sat}, the primes away from $xyK$ at which $z$ meets $P_0$ with multiplicity one contribute $(d+o(1))h(z)$ to the truncated count.
\end{lem}
\begin{proof}
We have $h(z)=\log M+O(1)\sim3\log x$. Apply \eqref{eq:curve} to $S\cup P_0$, including all geometric conjugates. Primes of $xyK$ contribute at most $\log\rad(xyK)\le h(z)+o(\log x)$. Elsewhere, outside fixed bad primes, all contacts are with $P_0$. Their full multiplicity sum, weighted by $\log p$, is at most $d h(z)+O(1)$ by evaluating a primitive homogeneous equation at primitive coordinates. The truncated sum must reach this bound up to $o(\log x)$. Thus contacts of multiplicity at least two have total weight $o(\log x)$ even with multiplicities.
\end{proof}

\section{Rational lifts at the Hall scale}\label{sec:thin}
\begin{prop}[Necessary ramification]\label{pr:profile}
Assume \hypA. Let $\phi:C\to\PP^1$ be a morphism from a smooth projective geometrically integral curve over $\Q$, of degree $d\ge2$. Suppose $z=\phi(P)$ for rational $P$ along a sequence with $x\to\infty$ and $K\le x^{1/2+o(1)}$. Then $C\simeq\PP^1$ over $\Q$, all branch values belong to $S$, and $d=6m$. The ramification indices, written as partitions, are exactly one of the following two possibilities.
\begin{center}
\begin{tabular}{@{}llll@{}}
\toprule
 & Above $0$ & Above $1$ & Above $\infty$ \\ \midrule
I  & $3^{2m}$ & $2^{3m-1}1^2$ & $(5m)\,1^m$\\
II & $3^{2m}$ & $2^{3m}$ & $(5m/2)^2\,1^m$\\
\bottomrule
\end{tabular}
\end{center}
In type II, $m$ is even and the two multiple poles are real quadratic conjugates. In type I the unique multiple pole is rational.
\end{prop}
\begin{proof}
Put $D=\phi^{-1}(S)_{\mathrm{red}}$. We have $h(z)=\log M+O(1)$ and $h_1(P)\sim\log X/d$. Away from finitely many primes any contact with $D$ lies over a prime dividing $xyK$. By \eqref{eq:curve} and Lemma~\ref{le:once} we get $2g_C-2+\#D\le d$. Riemann--Hurwitz gives the reverse inequality, with equality precisely when every branch value lies in $S$.

If the genus is positive and there is a multiple pole, apply \eqref{eq:curve} to just the set of multiple poles. Away from finitely many primes a contact forces $p^2\mid K$, so the count is $o(\log X)$ by \eqref{eq:sat}. The coefficient on the left is positive. If every pole is simple, use all $d$ poles instead. The left side is at least $(1+o(1))\log X$ and the right side is at most $\log K+o(\log X)$. Both alternatives are impossible. Thus the genus is zero, and a rational point identifies $C$ with $\PP^1$.

Write $\phi=F/G$ with coprime integral binary forms of degree $d$, and take $P=[a:b]$ with $\gcd(a,b)=1$, $H=\max(|a|,|b|)$. In expressions for values we suppress $(a,b)$. The common divisor of $F,G$ divides their nonzero resultant. By compactness on $\max(|a|,|b|)=1$ and homogeneity, $\max(|F|,|G|)\asymp H^d$. Hence for some signed rational $\lambda$,
\begin{equation}\label{eq:lifts}
 x^3=\lambda F,\quad y^2=\lambda(F-G),\quad k=\lambda G,\qquad
 |\lambda|\asymp g,\quad H^d\asymp X/g .
\end{equation}
Both $|F|$ and $|F-G|$ are $\asymp H^d$. Each fixed irreducible factor of either form consequently has absolute value $\asymp H^{\deg(\text{factor})}$.

Every index over zero divides three. Indeed, if a factor of $F$ occurs to exponent $e\nmid 3$, its value cannot be divisible by a prime $p\parallel x$ absent from $yK$, outside the fixed primes of bad reduction. At such a prime the valuation of $F$ is exactly three and different factors have disjoint reductions. The entire contribution from the remaining primes to $F$ is $X^{o(1)}$, by Lemma~\ref{le:once} and the bounded resultant. This contradicts the growth of the factor. The argument for $F-G$ gives indices dividing two above one.

There is at least one multiple pole. Otherwise a degree-$d$ cover branched only over zero and one would have one point of index $d$ above each, by Riemann--Hurwitz. This would force $d\mid\gcd(3,2)$. Factor $G=UV$, with $U$ the product of the simple factors and $V$ containing the others to full multiplicity, absorbing fixed constants. For $p\parallel K$ we have $p\nmid g$ (every prime dividing $g$ occurs at least twice in it), so outside a fixed set $p$ divides $U$. Thus
\[
       P(K)\ll |U|,\qquad |U V|\asymp K/g,\qquad |V|=H^{o(1)} .
\]
The normalized direction $(a/H,b/H)$ must approach the real zero set of $V$. It stays away from the zero set of $U$, hence $|U|\asymp H^{s}$ with $s=\deg U$. Taking logarithms yields $s=d/6$.

Let $a_0,b_1$ count the simple points above zero and one respectively, and let $q\ge1$ be the number of distinct multiple poles. Counting the $d+2$ points of $D$ gives
\[
 \frac{d+2a_0}{3}+\frac{d+b_1}{2}+d/6+q=d+2,
 \qquad 4a_0+3b_1+6q=12 .
\]
The solutions are $(a_0,b_1,q)=(0,2,1),(0,0,2)$. Two distinct rational multiple poles would give two independent rational linear forms, both of size $H^{o(1)}$ at $[a:b]$, which is impossible. Thus in the second case the multiple poles are conjugate, necessarily real and of equal index. This proves the table.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:thin}]
A fixed $z$ gives only finitely many pairs with $R\le B$ since $K=x^3/|z|$. It suffices to consider a fixed cover contributing infinitely many pairs. The proof of Proposition~\ref{pr:profile} gives
\begin{equation}\label{eq:boundary}
          K\asymp gH^{d/6}|V|
             \asymp X^{1/6} g^{5/6}|V|.
\end{equation}
Since $|V|\ge1$, this rules out a sequence with $R\to0$. The comparison holds for all sufficiently large $x$ on this cover with $R\le B$, since the estimates above apply to any sequence of such pairs and the compactness bounds are uniform near the zero set of $V$. For $R\le B$, both $g$ and $|V|$ are bounded, so $\lambda$ runs over a finite set by \eqref{eq:lifts}.

For each of the finitely many choices $V(a,b)=v\ne0$ and $\lambda$ in \eqref{eq:lifts}, the equations
\[
           V(a,b)=v,\qquad x^3=\lambda F(a,b),\qquad
                         y^2=\lambda(F-G)(a,b)
\]
cut out a set finite over a plane curve in $(a,b)$. Its projection to the $(x,y)$-plane thus has Zariski closure of dimension at most one. Apply Proposition~\ref{pr:fixed} to these finitely many curves and include the zero-dimensional pieces. This proves the assertion on closed sets and the line case of Corollary~\ref{co:count}.
\end{proof}

\begin{cor}[Specialization]\label{co:spec}
Assume \hypA\ and suppose $R\to0$. For each fixed finite Galois extension of $\Q(z)$, with $z$ now the coordinate on the base, the specialization group at $x^3/k$ is eventually the full arithmetic Galois group. In particular, the fibre of any fixed geometrically integral cover of the line defined over a number field $L$ is eventually irreducible over $L$.
\end{cor}
\begin{proof}
Away from branch points, a proper specialization subgroup fixes a coset on some proper subgroup quotient, giving a rational point there \cite[Proposition 3.3.1]{serre}. The finitely many quotients give a thin set. A quotient with a larger constant field has no rational point. For the last assertion take a Galois closure over $\Q(z)$ containing the given function field and $L$. Surjectivity on the arithmetic group implies surjectivity onto the subgroup fixing $L$ after restriction to $\Gal(\ov\Q/L)$, because the action on constants specializes unchanged. This subgroup acts transitively on the sheets over $L$.
\end{proof}

\section{Logarithmic differentials on a surface}\label{sec:surface}
We now prove Theorem~\ref{th:main}. A sequence is \emph{generic} if it eventually avoids each fixed proper closed subset of its ambient variety. A Zariski dense set of rational points contains such a sequence, by enumerating the proper closed subsets over $\Q$ and at step $j$ avoiding the first $j$. For algebraic subvarieties over $\ov\Q$ one can take the union of the conjugates.

\paragraph{The hypothesis \hypV.}
We use the following part of \cite[Theorem~A]{voi} in dimensions one and two. For a smooth projective integral variety $Y$ over $\Q$, a reduced divisor $D$ with geometric normal crossings, a big line bundle $L$ and any fixed rational $\eta>0$, one has
\begin{equation}\label{eq:voi}
 \height_{K_Y+D}(P)\le N^{(1)}(D,P)+\eta\height_L(P)+O_\eta(1)
\end{equation}
for rational $P$ outside a fixed proper closed subset. We use absolute logarithmic heights. At finite primes, $N^{(1)}$ sums $\log p$ once per prime of contact with $D$, omitting any fixed finite set including bad reduction. We use standard properties of divisor heights and Weil functions \cite[Part B]{hs}. Along a generic sequence with $\height_L(P)=O(H)$ and $H\to\infty$, we can replace the last two terms by $o(H)$ as an upper error, by fixing $\eta$ arbitrarily small first. We may always take $L$ ample. On the line with the three marks $S$, this implies \hypA\ by evaluating at $a/c$ for $a+b=c$. The finite exceptional set is absorbed into the constant.

\paragraph{Setup.}
Consider a generic sequence of positive integral pairs with $R\le B$ and put $H=\log x$ from here through Section~\ref{sec:disc}. Necessarily $x\to\infty$. By Theorem~\ref{th:thin}, $z$ eventually avoids every fixed thin subset of the line. Suppose there are rational lifts on a subsequence to an integral generically finite cover of the plane with function field $L$. These lifts are generic on every fixed birational model. The image of any discarded lower dimensional locus has dimension at most one. A dense set of rational points on the cover also implies geometric integrality.

On any such model the height of a fixed projective embedding at the lifted points is $O(H)$. Each affine coordinate of the embedding on a dense chart is algebraic over $\Q(x,y)$. Use a fixed polynomial relation with the usual bound for the height of a root, excluding vanishing leading coefficients by genericity.

We use the same letters for functions and their values. As in the introduction,
\[
 a=y/x,\qquad x=a^2 z/(z-1),\qquad y=a^3 z/(z-1) .
\]
In particular $\Q(x,y)=\Q(z,a)$. The field $\Q(z)$ is relatively algebraically closed in $L$. Indeed any nontrivial finite subextension over $\Q(z)$ would yield a curve cover with rational points over all sufficiently late $z$ of the subsequence, contrary to Theorem~\ref{th:thin}. More explicitly, the relative algebraic closure of $\Q(z)$ in $L$ is finite over $\Q(z)$ and determines a rational map from the surface to the corresponding smooth projective curve. Genericity allows evaluation of this map along a tail.

Choose a smooth projective model $Y$ of $L$ on which $f=z$ and $a$ are morphisms to $\PP^1$ and
\[
               D=\big(f^{-1}S\ \cup\ a^{-1}\{0,\infty\}\big)_{\rs}
\]
has simple normal crossings, using resolution of singularities in characteristic zero. Put
\[
 \theta=\frac{dz}{z(z-1)},\qquad
 \Omega=\theta\wedge d\log a=-\frac{dx\wedge dy}{xy},
 \qquad E=\divi_Y(\Omega)+D-f^*(\infty).
\]
The divisor of a top differential here is an ordinary canonical divisor. To check effectivity along the fibre at infinity, put $t=1/z$. Then $\theta=-t\,d\log t/(1-t)$. The pullbacks of the logarithmic forms have at most logarithmic poles along $D$, so the factor $t$ gives the full fibre multiplicity. Equivalently, as a logarithmic one-form on the line marked at $S$, $\theta$ has a zero at infinity. Pullback and exterior product with $d\log a$ therefore show that $E$ is effective. The formula for $\Omega$ follows from $\theta=2d\log y-3d\log x$.

\begin{lem}\label{le:height}
For the lifted points $P$ one has $\height_E(P)=o(H)$. In addition, any fixed nonconstant $u\in L$ satisfies $\height(u(P))\gg_u H$ along the sequence.
\end{lem}

\begin{proof}
The first assertion follows from \eqref{eq:voi} after subtracting $\height(z)$, since $\height(z)\sim3H$ and $\log\rad(xyK)=3H+o(H)$ by Lemma~\ref{le:once}. Indeed $N^{(1)}(D,P)\le\log\rad(xyK)+O(1)$, since contact is tested by the two morphisms outside fixed bad primes. The height of an effective divisor is bounded below off its support.

For the second assertion it is important to allow a new boundary for each fixed function. If the second assertion fails, pass to a subsequence with $\height(u(P))=o(H)$. Then $u,z$ are algebraically independent over $\Q$. Otherwise, since $u$ is nonconstant, a polynomial relation bounds $\height(z)$ by $O(1+\height(u(P)))$. Resolve the additional map $u$ and include its zeros and poles in the reduced boundary. The additional truncated cost is at most $2\height(u(P))+O(1)=o(H)$.

On this new model both $\Omega$ and $\theta\wedge d\log u$ are nonzero sections of the log canonical bundle minus $f^*(\infty)$. Their ratio
\[
                 b=\frac{\theta\wedge d\log a}{\theta\wedge d\log u}
\]
has height $o(H)$. In fact the height of a ratio of sections is bounded above by the line bundle height plus $O(1)$, as seen by resolving the pencil and removing its effective fixed part.

Consequently $b$ is algebraic over $\Q(u)$. Otherwise $z$ is algebraic over $\Q(u,b)$ as $L$ has transcendence degree two, again contradicting $\height(z)\sim3H$.

Let $B_0$ be the relative algebraic closure of $\Q(u)$ in $L$ and put $n=[L:B_0(z)]$. Extend the derivation $\partial u=1,\ \partial z=0$ uniquely to $L$. It preserves $B_0$ by separability. The space of relative differentials over $\Q(z)$ is one-dimensional, so the definition of $b$ gives $d_{\rm rel}a/a=b\,d_{\rm rel}u/u$. The differential identity gives
\[
         \frac{\partial a}{a}=\frac{b}{u},\qquad
         \frac{\partial N}{N}=n\,\frac{b}{u},
         \quad N=\operatorname{Norm}_{L/B_0(z)}(a).
\]
The second equality follows by summing the logarithmic derivatives of the conjugates, since $b/u\in B_0$. Choose $z_0\in\Q$ with $c=N(z_0)$ defined and nonzero as an element of $B_0$. Specialization at $z_0$ commutes with $\partial$, so $\partial(a^n/c)=0$. The constants of $\partial$ in $L$ are algebraic over $\Q(z)$, since a transcendental constant would make $L$ algebraic over a field killed by $\partial$, contrary to $\partial u=1$. Relative algebraic closure now gives
\begin{equation}\label{eq:norm}
                         a^n=c\,F(z),\qquad F\in\Q(z)^*.
\end{equation}

Here $\height(c(P))=o(H)$ because $c$ is algebraic over $\Q(u)$. At every exclusive prime of $K$ outside a fixed exceptional set, $a$ is a unit and $z$ has a simple pole. Such primes have product $x^{1/2+o(1)}$. If $F$ has a zero or pole at infinity, \eqref{eq:norm} forces $c(P)$ to be a nonunit at every such prime, which is impossible since their log sum is at most $2h(c(P))=o(H)$. Thus $F(\infty)$ is finite and nonzero. But $|z|\to\infty$ and $|a|\sim\sqrt x$, so \eqref{eq:norm} contradicts the small height of $c(P)$ at the real place, where $\log|c(P)|=(n/2)H+O(1)$.
\end{proof}

\begin{cor}\label{co:sections}
On $Y_{\ov\Q}$ one has
\begin{equation}\label{eq:rigid}
              \dim H^0(Y_{\ov\Q},\cO(mE))=1\qquad(m\ge1).
\end{equation}
\end{cor}
\begin{proof}
Global sections commute with extension of the ground field. Since $E\ge0$, the constant function is a section. Any additional independent section over $\Q$ would supply a nonconstant $u\in L$ with $\divi(u)+mE\ge0$. Its height is at most $m\height_E(P)+O(1)=o(H)$ by comparison with the constant section, contradicting Lemma~\ref{le:height}.
\end{proof}

The restriction \eqref{eq:rigid} is the only arithmetic conclusion needed for the geometric step. In particular, it applies without requiring every sheet above a branch curve to ramify.

\section{The geometric generic fibre}
We give the geometric step separately. We work over $\ov\Q$.

\begin{lem}\label{le:fibration}
Let $Y$ be a smooth projective surface, $f:Y\to B=\PP^1$ a fibration with geometrically integral generic fibre and $a:Y\to\PP^1$ nonconstant on that fibre. Use $D,E$ as above. If \eqref{eq:rigid} holds then the geometric generic fibre has genus zero and $a$ has precisely two distinct zeros and poles in total on it.
\end{lem}

\begin{proof}
Let $g$ be the genus and let $n$ be the number of geometric points supporting the zeros and poles of $a$ on the generic fibre. Always $n\ge2$. Suppose $g\ge1$ or $n\ge3$. Write $\eta=d_{\rm rel}\log a$, viewed as a rational section of $\omega_{Y/B}=\omega_Y\otimes f^*\omega_B^{-1}$. Since $\divi_B(\theta)=-[0]-[1]$ as an ordinary differential,
\begin{equation}\label{eq:relative}
             E=\divi_{\omega_{Y/B}}(\eta)+D-f^*S .
\end{equation}
Here at a vertical divisor above a point with parameter $t$, the relative order of $\eta$ is the ordinary order of the top form $f^*(dt)\wedge d\log a$. A prime divisor is called horizontal if it dominates $B$, and vertical otherwise.

\paragraph{Base change.}
Choose a finite cover $\rho:B'\to B$ of smooth projective curves such that each ramification index over $S$ is divisible by every multiplicity of a component of the fibres over $S$. Adjoining $M$th roots of $z$ and $z-1$, for a common multiple $M$, suffices. Enlarge this extension to make all $n$ marks rational over the new function field. In the isotrivial case also make the smooth generic curve constant after this extension. This is possible because an isomorphism over the algebraic closure of the function field is defined over a finite extension. In genus one the marked points already provide sections.

Let $Y'$ be a smooth projective resolution of the normalized base change and let $\pi:Y'\to Y$ be the resulting generically finite morphism. The generic fibre stays integral. We may pass to a higher smooth model of $Y'$ whenever needed. Write $\eta'=d_{\rm rel}\log a$ on the new fibration over $B'$ and $D'_h$ for the reduced horizontal marks. For any prime divisor $T'$ mapping onto a prime divisor $T$ of $Y$ let $e$ denote the corresponding ramification index. We claim
\begin{equation}\label{eq:localcomp}
  \ord_{T'}(\eta')+\ord_{T'}(D'_h)\ \le\ e\,\ord_T(E),
\end{equation}
where the differential order uses the relative dualizing line bundle. For horizontal $T$ this is equality by separable base change on the generic fibre, where $D$ marks exactly the distinct zeros and poles of $a$.

For vertical $T$, let $m,m'$ be the fibre multiplicities of $T,T'$ and $l$ the base ramification index at the image of $T'$ in $B'$. Then $em=lm'$ and
\[
           e=l/\gcd(l,m),\qquad m'=m/\gcd(l,m).
\]

Indeed at a divisorial valuation, after an unramified extension and extraction of a unit root, the local base change amounts to adjoining an $l$th root of an $m$th power of a uniformizer. The formulas follow by normalization. Comparing the ordinary canonical divisors upstairs and downstairs and subtracting the base canonical divisors gives
\[
       \ord_{T'}(\eta')=e\,\ord_T(\eta)+(e-1)-m'(l-1).
\]
Over $S$ we have $m'=1$, so the correction is $e(1-m)$, exactly as in \eqref{eq:relative}. Away from $S$ it is nonpositive because $e\le l$ and $m'\ge1$. This proves \eqref{eq:localcomp}.

\paragraph{A second differential.}
For $g\ge1$ there is some $r\ge1$ and a nonzero global section $\sigma$ of $\omega_{Y'/B'}^{\otimes r}$ after the choices above and passage to a common resolution. We give the details.

\begin{itemize}
\setlength{\itemsep}{4pt}
\item For a constant generic curve, take a nonzero regular differential on the fixed curve and use the product model.
\item For a nonisotrivial curve of genus one take the relatively minimal elliptic surface with section. The nonconstant $j$-invariant forces a singular fibre. Its arithmetic Euler characteristic $\chi(\cO)$ is positive by the Euler number formula. Indeed $12\chi(\cO)$ is the sum of the Euler numbers of the singular fibres, each positive in characteristic zero. The canonical bundle formula identifies the relative dualizing sheaf with the pullback of a line bundle of degree $\chi(\cO)$ on $B'$ \cite[Theorem~6.8 and \S6.7]{ss}. Some power of this line bundle has a nonzero section.
\item For a nonisotrivial curve of genus $g\ge2$ use a smooth relatively minimal model $Z\to B'$. The positivity theorem of Arakelov gives $K_{Z/B'}^2>0$ \cite[Theorem~0.1(iii)]{bz}. For $r\ge2$ the restriction of $K_Z-rK_{Z/B'}$ to a general fibre has negative degree. Thus $H^2(Z,rK_{Z/B'})=0$ by duality, and $\chi(\cO_Z(rK_{Z/B'}))=\frac12 r^2K_{Z/B'}^2+O(r)$ by surface Riemann--Roch. Thus there are nonzero sections for large $r$.
\end{itemize}
These classical statements over $\CC$ apply after extending scalars, and nonvanishing descends by base change for global sections. In each case a common smooth resolution over $B'$ carries the pulled back section since the discrepancy of a birational morphism of smooth surfaces is effective.

For $g=0$ and $n\ge3$, the split generic curve has a coordinate $b$ with zero and pole two of the marked points. Use $\sigma=d_{\rm rel}\log b$ and $r=1$. It has simple poles at the two selected horizontal marks, is regular at the others, and has no vertical poles in the relative dualizing line bundle. For the last assertion take a base uniformizer $t$ and a parameter $s$ at a vertical prime. Write $t=s^{m'}u$ and $b=s^j v$ with units $u,v$. Then $dt\wedge d\log b$ is regular, as the possible singular term contains $ds\wedge ds$.

\paragraph{Descent.}
In either case the rational function $w=\sigma/(\eta')^{\otimes r}$ is nonconstant. It vanishes at some horizontal mark, since $\eta'$ has a simple pole at every such mark and $\sigma$ is regular at at least one. In both constructions $\divi(\sigma)+rD'_h\ge0$ in the relative bundle. At every divisor lying over a divisor of $Y$, \eqref{eq:localcomp} gives
\[
               \ord_{T'}w\ge-r e\,\ord_T E .
\]
Take the characteristic polynomial of $w$ in the finite function field extension induced by $\pi$. At the valuation of $T$, all its conjugates have order at least $-r\ord_T E$ when measured in the base normalization. Indeed every extension of this divisorial valuation occurs on the normalization and remains visible on its resolution. Hence the $j$th elementary symmetric coefficient has divisor at least $-jr E$. At least one coefficient is nonconstant, since the constant field is algebraically closed. This contradicts \eqref{eq:rigid}. No estimate at a divisor contracted to a point of $Y$ is needed in this step.
\end{proof}

\section{Excluding the last fibre map}
\begin{proof}[Completion of the proof of Theorem~\ref{th:main}]
Return to the arithmetic situation. Since $\Q(z)$ is relatively algebraically closed in $L$, the generic fibre is geometrically integral. By Lemma~\ref{le:fibration} it has genus zero, and $a$ has just one geometric zero and one geometric pole. Both are rational over $\Q(z)$ by uniqueness. A coordinate $b$ over $\Q(z)$ with this zero and pole gives
\[
               a=c(z)b^d,\qquad c\in\Q(z)^*,\qquad
               d=[L:\Q(z,a)] .
\]

Every order of $c$ off $S$ is a multiple of $d$. Indeed Lemma~\ref{le:basic} supplies simple contacts with each fixed orbit of such zeros and poles, at good primes where $a$ is a unit. At such a prime $\ord_p c(z)$ equals the order of $c$ at that closed point, while $\ord_p(c(z)b^d)=0$. The order at infinity is also a multiple of $d$ by the exclusive primes of $K$. Writing $A_0=\ord_0 c$, $A_1=\ord_1 c$, the sum of orders on the line gives
\[
             A_0+A_1\equiv0\pmod d.
\]
At exclusive primes of $x$ we have $\ord_p z=3$ and $\ord_p a=-1$. At those of $y$ we have $\ord_p(z-1)=2$ and $\ord_p a=1$. Thus
\[
             3A_0\equiv-1,\qquad 2A_1\equiv1\pmod d .
\]
These relations imply $3A_1\equiv2A_1\equiv1\pmod d$, hence $d=1$.
Thus a generic sequence cannot lift to a fixed cover of degree greater than one. If the points in Theorem~\ref{th:main} with $R\le B$ were dense, one member of the defining finite union would already contribute a dense set. It would have to be a cover of degree at least two, giving just such a sequence. This proves the proper closed subset assertion. Proposition~\ref{pr:fixed} now gives Corollary~\ref{co:count}, and taking $B=1$ gives the lower bound.
\end{proof}

\begin{cor}[A power improvement]\label{co:power}
Assume \hypV. Let the cover have degree greater than one and suppose that $\Q(z)$ is relatively algebraically closed in its function field. Then for some $\delta>0$ the pairs in its rational image with $0<K\le x^{1/2+\delta}$ lie in a proper closed subset of the plane.
\end{cor}
\begin{proof}
Otherwise choose a generic sequence using $\delta=1/j$ at step $j$, with $x\to\infty$. Lemmas~\ref{le:once} and~\ref{le:basic} still apply, since $K\le x^{1/2+o(1)}$. In particular $a\sim\sqrt x$, $|z|\to\infty$ and all the height and contact estimates are unchanged. Relative algebraic closure was the sole use of the line theorem on the surface. The same proof gives degree one, a contradiction.
\end{proof}

\section{Polynomial values and common factors}
Assume \hypV\ throughout this section and the next. The next estimate uses a generic sequence in the plane with $0<R\le B$ as in Section~\ref{sec:surface}. This always applies to a sequence with $R\to0$ by Proposition~\ref{pr:fixed}.

\begin{thm}\label{th:rad}
For every fixed nonzero squarefree polynomial $F\in\Z[X,Y]$,
\[
                \frac{|F(x,y)|}{\rad(F(x,y))}=x^{o(1)} .
\]
For any two fixed nonzero polynomials $F_1,F_2\in\Z[X,Y]$ coprime over $\Q$ we have
\[
                \gcd(F_1(x,y),F_2(x,y))=x^{o(1)}.
\]
Every fixed nonconstant polynomial in $\Q[X,Y]$ has absolute value at least $x^\delta$ eventually for some $\delta>0$ depending on the polynomial and the sequence.
\end{thm}

\begin{proof}
The last assertion follows from Lemma~\ref{le:height} on the plane model itself, since the values have bounded denominators. For the first assertion we may remove factors of $XY(X^3-Y^2)$ using \eqref{eq:sat}. For the remaining squarefree part we will prove the stronger estimate with primes of $xyK$ omitted from its radical.

Use a smooth projective birational model $Y$ of the plane resolving the maps $x,y,k,z,a$ to lines. Take the model to dominate the standard projective plane by a composition of point blowups. Let $D$ be the reduced union of the zeros and poles of $x,y,k,z,z-1,a$ and let $G$ be the strict transform of the closure of $F=0$. Resolve so that $D+G$ has simple normal crossings. Here $F$ denotes the remaining part, so $D,G$ share no component. We again have
\[
 E=\divi(\Omega)+D-f^*(\infty)\ge0,\qquad
 \height_E(P)=o(H).
\]
Indeed the extra components of $D$ can meet the lifted points on reduction only at primes of $xyK$, outside a fixed finite set.

On the inverse image of the affine plane let $J$ be the effective divisor of $dx\wedge dy$. Write $\lambda_{A,p}$ for a local height of a divisor $A$, normalized so that a zero of valuation $j$ contributes $j\log p$ at good primes. On this affine inverse image the identity of divisors is
\[
               J=E+\divi(xy)+f^*(\infty)-D.
\]
At our integral pairs the finite local heights of $J$ therefore satisfy
\begin{equation}\label{eq:jac}
  \sum_{p<\infty}\lambda_{J,p}(P)
     \le \height_E(P)+\log\frac{xyK}{\rad(xyK)}+O(1)=o(H).
\end{equation}
In fact $\lambda_{f^*(\infty),p}$ is at most $\ord_p(K)\log p$ up to a bounded local term, and $D$ costs at least $\log p$ for each prime of $xyK$ at good reduction.

For clarity, take closures of affine divisors on $Y$ to compute these local heights. Terms supported over the line at infinity have bounded local height on the compact inverse image of $\Z_p^2$ in $Y(\Q_p)$ and contribute zero for all good $p$ with the model metrics. All other local comparisons have bounded errors at the fixed bad primes, by the same compactness after subtracting the stated divisors. The real local heights of effective divisors are bounded below. These facts justify \eqref{eq:jac} even if valuations at some bad prime grow.

On the affine inverse image the zero divisor of $F$ is $G+J_1$ with $0\le J_1\le C_F J$. Indeed the strict transforms have multiplicity one by squarefreeness, and every exceptional curve over an affine point is in the zero divisor of $dx\wedge dy$, since the differential there has rank at most one along the curve. There are only finitely many such curves. Summing local heights as above now gives
\[
              \height_G(P)\ge\log |F(x,y)|-o(H).
\]
On the other hand applying \eqref{eq:voi} with $D+G$ and subtracting $\height(z)$ gives
\[
 \height_G(P)\le
       \sum_{\substack{p\mid F(x,y)\\p\nmid xyK}}\log p + o(H).
\]
Indeed the total count is at most $\log\rad(xyK F(x,y))+O(1)$, and $\height_E$ is bounded below. This proves the asserted radical bounds. For the gcd apply the first assertion to the product of the distinct irreducible factors of $F_1 F_2$. Every common prime outside fixed contents occurs at least twice in this product at $(x,y)$. Every prime of total exponent at least two in the squarefree product contributes, with its full exponent, at most twice its contribution to the logarithmic radical loss. The multiplicities in the original polynomials are bounded. Fixed contents contribute only $O(1)$ beyond this estimate. Thus the gcd has logarithm $o(H)$.
\end{proof}

\begin{cor}\label{co:poly}
Assume \hypV. Let $\Phi=(P,Q)$ be a fixed polynomial map of the plane defined over $\Q$. Unless $\Phi$ is a polynomial automorphism over $\Q$, the two conclusions of Theorem~\ref{th:main} and the count and limit statement in Corollary~\ref{co:count} hold for the positive integral pairs in $\Phi(\Z^2)$.
\end{cor}

\begin{proof}[Proof of Corollary~\ref{co:poly}]
Theorem~\ref{th:main} applies to a nondominant map or one of degree at least two. A remaining map is birational. If its inverse has a coordinate $A/B$ with coprime integral polynomials and $B$ nonconstant, the denominator at a generic bounded-ratio sequence grows as a positive power of $x$ by Theorem~\ref{th:rad}. Only a subpower part can cancel. Thus that coordinate cannot be integral. This excludes a generic bounded-ratio sequence in the image and proves containment in finitely many curves. The count and the lower bound follow by Proposition~\ref{pr:fixed}. If neither inverse coordinate has a nonconstant denominator the map is a polynomial automorphism over $\Q$.
\end{proof}

\section{Specializations and discriminants}\label{sec:disc}

For a nonzero polynomial $F\in\Q[X,Y]$, write it uniquely as a linear combination of
\[
       X^iY^j(X^3-Y^2)^l,\qquad i,l\ge0,\quad j\in\{0,1\},
\]
by division by the monic quadratic relation for $Y$ with the extra variable $X^3-Y^2$. Let $w(F)$ be the maximum of $2i+3j+l$ over its nonzero coefficients. Along any sequence with $R\to0$,
\begin{equation}\label{eq:weight}
                 \log |F(x,y)|=\tfrac12 w(F) H+o(H).
\end{equation}
For a fixed weight and $l$, parity fixes $j$ and hence $i$. Among terms of top weight the least $l$ thus gives a unique leading term because $R\to0$ and $y\sim x^{3/2}$. It dominates all lower weights by $R=x^{o(1)}$.

\begin{thm}\label{th:disc}
Assume \hypV. Let $L/\Q(X,Y)$ be a fixed finite extension of degree $n$ and let $W$ be the normalization of $\A^2$ in $L$. Let $F_i$ be primitive integral equations for the distinct irreducible affine branch curves over $\Q$. At a geometric generic point of such a branch, let the ramification indices on the geometric sheets be $e_{i1},\ldots,e_{ir_i}$, including ones, with sum $n$. Conjugate components have the same indices. Put $I_i=\sum_j(e_{ij}-1)$. Along any sequence with $R\to0$, the fibre is eventually a field $L_{x,y}$ of degree $n$, the specialization group of the Galois closure is the full arithmetic group, and
\begin{equation}\label{eq:disc}
         \frac{\log|\disc L_{x,y}|}{\log x}
              \longrightarrow \frac12\sum_i I_i\,w(F_i).
\end{equation}
\end{thm}

\begin{proof}
Exclude the branch curves and any required shrinking of the affine open. A proper specialization group of the Galois closure fixes a coset on a proper subgroup quotient. There are only finitely many such quotients, all giving thin images \cite[Proposition~3.3.1]{serre}. Theorem~\ref{th:main} excludes each of them eventually. This proves the group assertion and the field assertion by transitivity. It also follows that each fixed irreducible polynomial in $\Q(X,Y)[U]$ of positive $U$-degree specializes to an irreducible polynomial for all sufficiently late terms. Use its splitting field and exclude poles, vanishing leading coefficients and discriminants.

For the discriminant, remove finitely many geometric points from each affine branch curve, including all singularities and intersections. Enlarge the excluded sets so that the normalization is smooth above the remaining strata and that each reduced component over a stratum is smooth and \'etale over that stratum, with distinct components disjoint there. These properties hold at the generic points by normality in codimension one and characteristic zero. After excluding finitely many primes they hold on integral models, by spreading out the finite morphism and the strata. Away from the branch locus and any residual closed subset of codimension two the map is \'etale.

Here is the local calculation. Over a smooth branch with local parameter $t=F_i$ and a complementary coordinate $v$, after passing to a strictly henselian neighbourhood a preimage of index $e$ has local equation $t=u s^e$, where $s=0$ defines the smooth component above it and $u$ is a unit. The two functions $s,v$ give \'etale coordinates there, since the reduced component is \'etale over the branch. Exclude the primes dividing any $e$. Absorb $u$ by extracting its $e$th root. Thus, after unramified extension and completion, specialization at a point meeting the stratum with $\ord_p F_i(x,y)=1$ is given on this branch by
\[
                         s^e=F_i(x,y).
\]
This is Eisenstein for $e>1$, with tame discriminant exponent $e-1$. Unramified sheets contribute zero. Summing on the geometric sheets gives $I_i$.

To account for the removed subsets take auxiliary integral polynomials vanishing on them and coprime to the relevant $F_i$. For any isolated residual subset outside the curves take two coprime polynomials vanishing on it. The gcd estimate in Theorem~\ref{th:rad} bounds the sum of the logarithms of these exceptional primes by $o(H)$, after fixed primes are excluded. The same theorem for $\prod_i F_i$ shows that multiple or simultaneous contacts, including their full powers, cost $o(H)$. The contributions at any fixed bad primes to $\log|F_i(x,y)|$ are likewise $o(H)$ by the radical estimate. The discriminant exponent in degree $n$ is bounded at every prime by $n(1+\ord_p(n!))$, for instance by the local different bound \cite[Chapter III]{local}. Hence
\[
             \log|\disc L_{x,y}|
                   =\sum_i I_i\log|F_i(x,y)|+o(H),
\]
which together with \eqref{eq:weight} proves \eqref{eq:disc}.
\end{proof}

\paragraph{Example.} For $U^2=X^3-Y^2$ the affine branch is $F=X^3-Y^2$. Here $w(F)=1$ and the nontrivial index is two. The limiting exponent is $1/2$, as also follows directly from \eqref{eq:sat}. It is the weight after cancellation along the cusp that matters in \eqref{eq:disc}.

\paragraph{A non-Galois example.}
Take $U^3+(X+1)U+Y=0$. Solving for $Y$ identifies its total space with the plane with coordinates $X,U$. Projection has degree three, so the polynomial is irreducible. Its discriminant is $-F$ for the irreducible polynomial $F=4(X+1)^3+27Y^2$. The group is $S_3$ and the generic branch has one double root and one simple root. Since $F=31X^3+12X^2+12X+4-27(X^3-Y^2)$, its weight is six. Along any sequence with $R\to0$, the cubic fields therefore have $|\disc L_{x,y}|=x^{3+o(1)}$. In particular the thin set defined by a rational root of this cubic cannot contain such a sequence.

\section{Moving maps and small discriminants}\label{sec:moving}
We return to the line and the notation $X=\max(x^3,y^2)$ of Section~\ref{sec:prime}. This last result addresses the dependence on the thin set when the map and its field of definition vary. It does not use the surface inequality.

For a number field $L$ put $\delta_L=\log|\disc L|/[L:\Q]$. Write $h$ for the absolute logarithmic projective height with sup norms, including at infinity. For a map $\phi=F/G$ of degree $d$ on $\PP^1$ use the joint height of the coefficients of the relatively prime degree-$d$ forms $F,G$.

The additional input \textbf{(B)} from \cite[Theorem B]{abc} is the following. For fixed positive integers $n,r$ with $r\ge3$, and fixed $\eta>0$, every squarefree binary form $D$ of degree $r$ over a field $L$ of degree at most $n$ and every $t\in\PP^1(L)$ with $D(t)\ne0$ satisfy
\begin{equation}\label{eq:moving}
 (r-2-\eta)h(t)\le\calN_L(D,t)+O_{n,r,\eta}(1+h(D)+\delta_L).
\end{equation}
The count sums $\log N\mathfrak p/[L:\Q]$ over distinct finite primes of contact after normalizing the coordinates of the point and the coefficients of the form separately at each prime. This contains \textbf{(A)} by taking the three rational marks.

\begin{thm}[Bounded-degree lifts]\label{th:move}
Assume \textbf{(B)}. For each pair of bounds $d_0\ge2,n\ge1$ there exist $c,\delta>0$ depending only on those bounds such that
\[
 \left.
 \begin{gathered}
 z=\phi(t),\quad t\in\PP^1(L),\quad [L:\Q]\le n,\quad \phi\in L(T),\\
 2\le\deg\phi\le d_0,\qquad h(\phi)+\delta_L\le\delta\log x
 \end{gathered}
 \right\}
 \quad\Longrightarrow\quad K\ge c\sqrt x .
\]
For $R\le B$ and fixed $B>0$, after possibly decreasing $\delta$ depending on $B$, the values $z$ in these hypotheses belong to a single fixed thin set. Consequently the counting and accumulation conclusions of Corollary~\ref{co:count} also apply.
\end{thm}

\begin{proof}
Work along a sequence with $x\to\infty$, $R\le B$, $[L:\Q]\le n$, fixed $d=\deg\phi$ and $h(\phi)+\delta_L=o(\log X)$. We construct a finite list of thin sets depending just on the degree bound and show that no such sequence can avoid their union. This implies the uniform assertion. Indeed, otherwise choose successively $\delta=1/j$ and points outside the union with $x\to\infty$. Finitely many bounded $x$ with $R\le B$ may be added to the set. Taking $B=1$ gives the first assertion, since $R>1$ is harmless.

\paragraph{Only three branch values.}
Let $D$ be a reduced form for $F G(F-G)$, of degree $r\ge3$ since the three fibres are disjoint and nonempty. The fixed-degree height rules give
\[
 h(D)\ll_d 1+h(\phi),\qquad
 d h(t)=h(z)+O_d(1+h(\phi)).
\]
For the first bound, each root has height $O_d(1+h(\phi))$ by the polynomial root bound. Multiply one linear factor for each distinct root. For the second, the upper estimate follows by evaluation and the lower by the homogeneous resultant identities for the two coordinate powers. More explicitly, scaling one nonzero coefficient to one makes all coefficient heights $O(1+h(\phi))$. The B\'ezout coefficients from the Sylvester matrix and the inverse resultant have the same bound with constants depending on $d$.

The total normalized log norm of primes of bad reduction of the map is $O_d(1+h(\phi))$, by the same coefficient and resultant bounds. At all other primes a contact with $D$ gives a contact with $S$ downstairs. This follows by multiplying primitive linear factors over a splitting field and reducing. The sum of normalized log norms over primes above a rational $p$ is at most $\log p$. Thus
\[
 \calN_L(D,t)\le\log\rad(xyK)+o(\log X)\le(1+o(1))\log X.
\]
Take a subsequence with fixed $r$. Since $h(t)\sim(\log X)/d$, \eqref{eq:moving} implies $r\le d+2$. Riemann--Hurwitz forces equality and $\phi$ is a Belyi map.

\paragraph{A finite list.}
Send one preimage of each of $0,1,\infty$ to $0,1,\infty$ by an automorphism of the source. Adjoin these three points to $L$ to get $L'$. Its degree remains bounded and $\delta_{L'}=o(\log X)$. Indeed each coordinate adjoined has bounded degree and height $o(\log X)$. Its minimal polynomial has coefficients of logarithmic size $o(\log X)$, and multiplying the coordinate by the leading coefficient gives an integral generator of the same height order. Adjoin these integral elements successively. At each step the relative field discriminant divides the discriminant of the relative minimal polynomial of the element. The latter is a product of differences of conjugates, of bounded degree and height $o(\log X)$. Its absolute norm thus has logarithm $o(\log X)$. The tower formula proves the claim.

There are only finitely many such normalized maps of degree at most $d_0$ by the permutation description of Belyi maps \cite{sv}. There are finitely many monodromy triples and finitely many choices of the three marked inverse images, which remove coordinate freedom. For each normalized map take its coefficient field $L_0$ and the thin exceptional set for irreducibility over $L_0$ in the proof of Corollary~\ref{co:spec}, including branch values. This construction is independent of the sequence. Outside their union the transformed $t$ generates over $L_0\subset L'$ the degree-$d$ field of the entire fibre.

\paragraph{Ramification prevents small discriminant.}
For a fixed normalized cover over $L_0$, at all but finitely many rational primes we may pass to an unramified local extension to separate the points over $S$. Near a point of index $e$ the local map is an $e$th power times a unit. Over the maximal unramified extension the unit has an $e$th root by Hensel's lemma, with $p\nmid e$. Hence a base contact of order $a$ gives inertia cycles of length $e/\gcd(e,a)$ on these $e$ sheets. This is the tame local calculation in specialization theory \cite[Section 2.2]{leg}.

Some index over $0,1,\infty$ fails to divide $3,2,1$, respectively. Otherwise there would be no multiple pole, forcing $d\mid 3$ and $d\mid 2$ as in Proposition~\ref{pr:profile}. Choose a failing index. At each good prime occurring once only in the corresponding integer $x,y,K$ the order of contact of $z$ is respectively $3,2,1$. We exclude also primes ramified in $L_0$. The field of the whole fibre is therefore ramified over at least one place above this prime. Since this field is contained in $L'$, all those primes divide $\disc L'$. Their logarithms sum to at least $(1/6-o(1))\log X$ by Lemma~\ref{le:once}. This contradicts the degree and discriminant bounds on $L'$.
\end{proof}

\paragraph{Scope.}
The results allow a hypothetical sequence with $R\to0$ that eventually escapes each fixed thin set. For the moving theorem both the degree bounds and the height and discriminant restriction matter. No uniform assertion for an arbitrary sequence of covers follows from the fixed-cover results.

\end{document}